\documentclass[11pt]{article}
\usepackage[letterpaper,hmargin=1in,vmargin=0.92in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,lmodern,microtype,xcolor,fancyhdr}
\definecolor{ink}{HTML}{144F61}
\usepackage[colorlinks=true,allcolors=ink]{hyperref}
\hypersetup{pdfauthor={Christopher D. Long},pdftitle={Phantom abelian varieties and the arithmetic descent of level-one Hodge structures}}
\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}\newcommand{\et}{\mathrm{\acute et}}\newcommand{\dR}{\mathrm{dR}}
\newcommand{\tf}{\mathrm{tf}}\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Aut}{\operatorname{Aut}}\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Res}{\operatorname{Res}}

\newcommand{\hexref}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newtheorem{theorem}{Theorem}\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}\newtheorem{proposition}[theorem]{Proposition}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\color{ink}\LARGE\bfseries Phantom abelian varieties and the arithmetic\\[4pt] descent of level-one Hodge structures\par}
\medskip
{\small Christopher D. Long \quad $\cdot$ \quad Preprint \quad $\cdot$ \quad 29 December 2026}
\end{center}
\begin{abstract}
Let $X$ be smooth projective over a subfield $K$ of $\C$ and let $r$ be a nonnegative integer. We realize the maximal effective weight-one Hodge substructure of $H^{2r+1}(X)(r)$ by an abelian variety over $K$. One integral Betti marking identifies its first cohomology with the saturated lattice modulo torsion, induces equivariant identifications at every prime and descends in filtered de Rham cohomology. In particular this answers the rational phantom question for threefolds with $h^{3,0}=0$. We use OpenAI's comparison of filtrations and its assembled number-field comparison theorem. Passing to a disjoint union over $\Q$ gives a single rational tuple for all conjugates. Summing the conjugate markings without averaging then recovers the exact lattice. Two examples explain the qualifications concerning torsion and uniqueness.
\end{abstract}

\section{The question and the answer}
Fix a field $K\subset\C$, its algebraic closure $\bar K$ in $\C$, a smooth projective variety $X/K$, and an integer $r\geq0$. Put $m=2r+1$ and set
\[
 V_{\Z}=H^m(X(\C),\Z(r))_{\tf},\quad V=V_{\Z}\otimes\Q,\qquad
 V_{\ell,\Z}=H^m_{\et}(X_{\bar K},\Z_\ell(r))_{\tf}.
\]
Here $\tf$ means quotient by torsion. Use comparison throughout, so
$V_{\ell,\Z}=V_{\Z}\otimes\Z_\ell$ and $V_\ell=V\otimes\Q_\ell$.
Let $W\subseteq V$ be the sum of all rational Hodge substructures of types
$(1,0),(0,1)$, and $\Lambda=W\cap V_{\Z}$. This sum again has those types.
Mazur's question \cite{Maz,ACMV}, in the case $W=V$, asks for a realization of $V_\ell$ as the first cohomology of an abelian variety over $K$.

\begin{theorem}[Marked phantom]\label{main}
There is an abelian variety $A/K$ with an integral Hodge isomorphism
\[
 a:H^1(A(\C),\Z)\ \xrightarrow{\sim}\ \Lambda
\]
whose composite into $V_{\Z}$ induces for every prime $\ell$ a $G_K=\Gal(\bar K/K)$-equivariant isomorphism
\[
 H^1_{\et}(A_{\bar K},\Z_\ell)\ \xrightarrow{\sim}\
 (W\otimes\Q_\ell)\cap V_{\ell,\Z}.
\]
The de Rham realization of $a$ followed by inclusion is defined over $K$ and identifies $H^1_{\dR}(A/K)$ with a filtered subspace of $H^m_{\dR}(X/K)(r)$. The marked object is unique up to unique marked $K$-isomorphism.
\end{theorem}

In particular if $H^{p,q}(X)=0$ for $p+q=m$ and $|p-q|>1$, the right side is all of $V_{\ell,\Z}$. In this case $A_{\C}^{\vee}$ is the Griffiths intermediate Jacobian, by the description of $\operatorname{Pic}^0(A)$ as $V_{\C}/(F^1V_{\C}+V_{\Z})$. Here we identify the twisted lattice with the usual Jacobian lattice by the common Tate factor. The marking is a single Betti map inducing the stipulated comparisons. We make no assertion of algebraicity of a correspondence inducing it. Morphisms of marked objects are group isomorphisms respecting this map.

For a threefold over $\Q$ with $h^{3,0}=0$, the dimension of $A$ is $h^{2,1}$. If integral $H^3$ is torsion-free we obtain Mazur's integral display at every prime. Section~6 shows why both the lattice convention and the marking matter for the formulation of this conclusion.

\clearpage\section{Comparison results used in the proof}
We use two consequences of OpenAI's results \cite{Mon,OAI}. We first explain the descent from these consequences. Sections~\ref{bridge}--\ref{reduction} prove them without using the descent. The logical order is
\[
 \begin{aligned}
 \text{\cite[\S\S4--5]{Mon}}&\ \Longrightarrow\ (\mathrm S),(\mathrm H)
       \ \Longrightarrow\ (\mathrm L),\\
 \text{\cite{OAI}, assembled comparison}&\ \Longrightarrow\ (\mathrm C),\\
 (\mathrm L),(\mathrm C)&\ \Longrightarrow\ \text{Theorem~\ref{induction}}
       \ \Longrightarrow\ \text{Theorem~\ref{main}} .
 \end{aligned}
\]
The last step uses the construction of Section~3 and the lattice argument of Section~4. Theorem~\ref{induction} gives transport at all primes, so the separate specialization in Lemma~\ref{transfer} is optional. Neither the additional hypothesis of Proposition~\ref{univ} nor the alternative analysis in Sections~\ref{seed}--\ref{direct} enters this proof.

\medskip\noindent
\textbf{(D) Dyadic transport.} For a complex abelian variety $B$ and a rational Hodge map $f:H^1(B,\Q)\to V$, every $\sigma\in\Aut(\C/K)$ carries its de Rham realization to that of a rational Hodge map
$f^\sigma:H^1({}^{\sigma}B,\Q)\to V$. The $2$-adic realization of $f^\sigma$ is the transport of $f_2$ by the canonical base-change maps, including the Tate twist. This is also the case $H^1(B)^\vee\otimes H^m(X)(r)$ of \cite[Thm.~1.2]{Goel}. In particular the transport is unique and respects composition of field automorphisms, by de Rham comparison.

\medskip\noindent
\textbf{(E) Common endomorphisms.} For a number field $k\subset\C$ and a smooth projective scheme $Y/k$ (finite disjoint unions allowed), put $U=H^m(Y(\C),\Q)$. There is a rational subspace $E\subset\End_{\Q}(U)$ with
\[
 \End_{G_k}(U\otimes\Q_p)=E\otimes\Q_p \qquad\text{for all primes }p
\]
in Betti coordinates. We need only odd $m$. For Theorem~\ref{main} it even suffices that each rational endomorphism commuting at $2$ commutes at every prime.

\medskip
The distinction between these inputs matters. Under (D) alone we will obtain the rational Hodge and filtered de Rham assertions, and the exact lattice at $2$. The construction gives an explicit possible finite index discrepancy at odd primes. No cycle-theoretic splitting is needed.

A model of $X$ over a finitely generated subfield $K_0\subset K$ suffices. The complex variety, $W$ and $\Lambda$ are unchanged. Equivariance passes to $K$ by restriction and comparison, and the de Rham realization by base change. We therefore take $K$ finitely generated for the proof. Write $H^1(B)$ for rational Betti cohomology and $H^1_p(B)$ for rational geometric \'etale cohomology. The case $W=0$ uses the zero abelian variety.

\section{A sum of conjugate markings}
The first step is due to Patrikis, Voloch and Zarhin \cite[Lemmas 3.5--3.6]{PVZ}. We retain the integral lattice in the restriction of scalars construction.
By the Riemann theorem on complex abelian varieties, choose $B/\C$ and a Hodge map
\[
 f:H^1(B)\xrightarrow{\sim}W\hookrightarrow V,\qquad
 f(H^1(B,\Z))=\Lambda.
\]
Indeed $W$ is polarizable by restriction, and a rational polarization may be scaled to an integral Riemann form on the appropriate dual lattice. No principal polarization is required.

\begin{lemma}\label{finite}
After identifying $B$ with the complex fibre of a model, $B$ and $f_{\dR}$ are defined over a single finite Galois extension $L/K$. Every $f^\sigma$ has image $W$.
\end{lemma}
\begin{proof}
Conjugation preserves the rank of the de Rham matrix. The image of $f^\sigma$ is effective of weight one, hence is contained in $W$, and the ranks are equal. Thus all conjugates of $B$ are isogenous to $B$ over $\C$.

For clarity, decorate $B$ with a polarization and a sufficiently high full level structure prime to its degree. Use level at least three and the fine moduli scheme of the given polarization type over $\bar K$. We recall why the point is algebraic. Indeed the isogeny class contains only countably many complex isomorphism classes, by finite subgroups of torsion. Each supports only countably many polarizations, since homomorphisms inject into maps of integral homology, and finitely many structures of the chosen level. The orbit of the decorated point over $\bar K$ is countable. In an affine chart over $\bar K$, any transcendental coordinate would have uncountably many conjugates by extension of transcendence bases, since $\bar K$ is countable. Pulling back the universal family gives the required model over a finite extension $L_0/K$.

Transfer $f$ to this model by the chosen complex isomorphism and apply (D) to that map. Use bases over $L_0$ for the two de Rham spaces. Under $\Aut(\C/L_0)$, the matrix of $f_{\dR}$ has countable orbit since all conjugates come from rational Betti maps between two fixed spaces. Its entries are algebraic over $L_0$ by the same argument. Take a finite Galois extension containing the entries and $L_0$. Only the de Rham coordinates of the map enter this argument.
\end{proof}

Write $\Delta=\Gal(L/K)$ and $R=\Res_{L/K} B$. For $s\in\Delta$ take any extension to $\Aut(\C/K)$. Since $f_{\dR}$ is defined over $L$, the resulting $f^s$ is independent of the extension. Form the rational Hodge map
\begin{equation}\label{sum}
 t:H^1(R)=\bigoplus_{s\in\Delta} H^1({}^sB)\longrightarrow V,
 \qquad (x_s)_s\longmapsto\sum_s f^s(x_s).
\end{equation}
The de Rham sum is equivariant for the semilinear permutation action since $u(f^s_{\dR})=f^{us}_{\dR}$. Each $g\in G_K$ extends to an automorphism of $\C$ by a transcendence basis. By (D), $t_2$ is $G_K$-equivariant. More explicitly, if $g\in G_K$ restricts to $u\in\Delta$, its transport $c_{g,s}$ carries summand $s$ to $us$ and
\[
 (f^{us})_2 c_{g,s}=\rho_{V,2}(g)(f^s)_2 .
\]
The identity summand gives surjectivity onto $W$. In particular the lattice
\begin{equation}\label{index}
 \Lambda'=t(H^1(R,\Z))=\sum_{s\in\Delta} f^s(H^1({}^sB,\Z))
 \quad\text{contains }\Lambda .
\end{equation}
At $2$ each summand maps into $V_{2,\Z}$ by transport from the identity summand, since both geometric lattices are preserved. Hence $\Lambda'\otimes\Z_2=\Lambda\otimes\Z_2$ by saturation. The sum, with no division by $[L:K]$, is important here.

\begin{lemma}\label{kernel}
Let $R/K$ be abelian and $t:H^1(R)\to V$ a rational Hodge map with $t_2$ equivariant. There is a unique abelian subvariety $i:A\hookrightarrow R$ over $K$ with $\ker i^*=\ker t$. Moreover $i^*$ is surjective on integral first cohomology.
\end{lemma}
\begin{proof}
Set $D=\ker t$. On the dual homology lattice take the intersection with $D^\perp$, the annihilator of $D$ in $H_1(R,\Q)$. This primitive sublattice defines a complex subtorus since $D$ is Hodge. It is algebraic by projectivity. Its rational homology determines it uniquely, and primitivity gives surjectivity on the dual integral lattices.

The subvariety is defined over $\bar K$. For example Poincar\'e reducibility realizes it as the image of an endomorphism after clearing denominators, and homomorphisms of abelian varieties are unchanged by an extension of algebraically closed fields. Its rational $2$-adic Tate module inside $V_2(R)=T_2(R)\otimes\Q_2$ is the annihilator of $\ker t_2$, hence $G_K$-stable. Two abelian subvarieties with the same rational Tate subspace coincide. Indeed the map from either one to the quotient by the other has zero Tate map, hence vanishes by faithfulness. Thus all conjugates agree and the closed subgroup descends to $K$.
\end{proof}

Apply Lemma~\ref{kernel} to \eqref{sum}. We obtain $t=a\,i^*$ with $a:H^1(A)\xrightarrow{\sim}W$. Its integral image is exactly $\Lambda'$. Surjectivity of $i^*$ implies equivariance of $a_2$. The same factorization in de Rham cohomology is over $K$ since the kernel inclusion holds after faithful extension to $\C$. Strictness follows over $\C$ from the Hodge map and hence over $K$. This proves the asserted result under (D) alone up to the odd index $[\Lambda':\Lambda]$ and odd-prime equivariance.

\section{From one prime to every prime}
We give a linear version of joint specialization, used by Wang for smooth projective lists (as reported in \cite[\S1.2]{Barez}, citing \cite{Wang}) and by Barez for mixed motives. It needs no comparison of algebraic groups at transcendental points.

\begin{lemma}\label{transfer}
For an abelian variety $P/K$ over a finitely generated $K\subset\C$, let
\[
 M=\Hom_{\Q}(H^1(P),V),\qquad
 I_p=\Hom_{G_K}(H^1_p(P),V_p)\subset M\otimes\Q_p.
\]
There is a rational subspace $I\subset M$ with $I_p=I\otimes\Q_p$ for every $p$.
\end{lemma}
\begin{proof}
Over a number field take
$Y=X\amalg(P\times\PP^r)$. K\"unneth provides a rational direct summand
$H^1(P)\otimes H^{2r}(\PP^r)=H^1(P)(-r)$ in degree $m$ with equivariant projection at every prime. Extend maps from this summand to $H^m(X)$ by zero on the remaining summands. This realizes $M$ as a rational block of $\End(H^m(Y))$, cancelling the twist on both sides. Intersect (E) with this block.

In general let $k$ be the algebraic closure of $\Q$ in $K$. Spread $X$ and $P$ out over a smooth geometrically integral $k$-variety $S$ with function field $K$, shrinking so both families are smooth projective. The embedding $K\subset\C$ gives a geometric generic base point $x$. The groups $I_p$ are invariants of the corresponding local systems under $\pi_1^{\et}(S,x)$, since $G_K$ surjects onto this group.

Fix $p$ and work simultaneously at $2$ and $p$. At either prime $q$ finitely many elements $\gamma_j$ of the fundamental group suffice to cut out $I_q$ as the common kernel of $\rho_q(\gamma_j)-1$ on $M\otimes\Q_q$. Choose them by successively decreasing the dimension. A nonzero minor of the stacked equations remains nonzero on sufficiently small open neighborhoods of the tuple. All tuples still fix $I_q$. Thus there is one finite quotient of the fundamental group such that any subgroup surjecting onto it has the same invariants at both primes. Explicitly, intersect open normal subgroups cutting out cosets within the chosen neighborhoods, at both primes. Surjectivity gives simultaneous representatives in every required coset. Rank zero imposes no constraint.

Hilbert irreducibility gives a closed point $s$ of $S$ whose decomposition image surjects onto this finite quotient. Indeed apply irreducibility to the connected finite \'etale cover for the quotient, composing with a generically finite projection to affine space and shrinking to the finite \'etale locus. A connected specialized fibre upstairs maps onto the downstairs fibre, hence both are spectra of fields. The upstairs fibre over that single closed point is connected, as required for the Galois cover. Surjectivity is unaffected by conjugation.

Choose a complex point above $s$ and a path from $x$ to it in $S(\C)$. Rational Betti parallel transport identifies both fibres, with the same path inducing the \'etale identifications at both primes by comparison. Consequently both invariant spaces come by scalar extension from a single rational subspace by the number field case at $s$. This subspace is determined by $I_2$ by faithful flatness, so it is independent of $p$. With just the weaker rational implication in (E), apply it to the transported rational block at $s$ and pull back along the path. This suffices to transfer a given rational map.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main} from the comparison results]
By Theorem~\ref{induction} the calculation after \eqref{sum} holds at every prime, so $t_\ell$ is equivariant. Alternatively, take $P=R$ in Lemma~\ref{transfer}. Since $t_2\in I_2$, the rational vector $t$ belongs to $I$. On the identity summand it carries the integral lattice into $V_{\ell,\Z}$. Every other summand is a Galois translate, and Galois preserves the integral lattices. Hence
\[
 \Lambda\otimes\Z_\ell\ \subseteq\ \Lambda'\otimes\Z_\ell\
 \subseteq\ (W\otimes\Q_\ell)\cap V_{\ell,\Z}
 =\Lambda\otimes\Z_\ell .
\]
Here the last equality follows by tensoring the inclusion of the primitive sublattice $\Lambda$ and its free quotient. The finite group $\Lambda'/\Lambda$ vanishes at every prime, so is zero. Surjectivity of $i^*$ gives equivariance of $a_\ell$ for every $\ell$.

In fact every individual conjugate maps onto $\Lambda$. At each prime the transport of $\Lambda\otimes\Z_\ell$ is the intersection of the transported rational image with the integral ambient group. The former is $W\otimes\Q_\ell$ by Lemma~\ref{finite}, and the latter is Galois stable. This proves equality at every prime and hence over $\Z$. In particular the projection $A_L\to B$ from the identity factor is an isomorphism, since its pullback on integral $H^1$ is $a^{-1}f$. This also checks that the construction has descended the prescribed complex variety itself.

Two marked solutions give a unique complex group isomorphism by integral weight-one full faithfulness. It is defined over $\bar K$ by rigidity. Equivariance at $2$ and faithfulness on Tate modules imply that every Galois conjugate equals it. This proves uniqueness over $K$, also after the base change in Section~2.
\end{proof}

\section{Consequences and limits}
\begin{corollary}[Recognition]\label{recognize}
For finitely generated $K\subset\C$ the following conditions are equivalent.
\begin{enumerate}\setlength{\itemsep}{0pt}
\item $W=V$.
\item There exists one marked abelian variety over $K$ as in Theorem~\ref{main} realizing all of $V_{\ell,\Z}$ for every $\ell$.
\item At one prime $p$, $V_p$ and $H^1_p(P)$ have isomorphic semisimplifications for some abelian variety $P/K$.
\end{enumerate}
The implication from \textup{(3)} to \textup{(1)} is independent of the two comparison inputs.
\end{corollary}
\begin{proof}
Only necessity remains. Spread the two varieties out as in Lemma~\ref{transfer}. Equality of traces holds on the fundamental group and hence at any closed point by restriction. There the semisimplifications agree by Brauer--Nesbitt. Restrict to a decomposition group above $p$. Hodge--Tate multiplicities are additive for de Rham representations, including their subquotients, so they agree for the two representations. With $\Q_p(-1)$ of weight $1$, the only possible weights are $0,1$. By smooth proper Hodge--Tate comparison a summand of type $(i,m-i)$ contributes weight $i-r$. Hodge numbers are locally constant in the smooth projective family. Thus $i=r,r+1$ exhaust the possibilities on $X$.
\end{proof}

\noindent\textbf{A weaker route for the rational question.}
Under (D) alone, in the case $W=V$ the constructed $A$ already gives
$V_\ell^{\mathrm{ss}}\simeq H^1_\ell(A)$ for every prime over finitely generated $K$. Indeed spread over a normal integral scheme of finite type over $\Z[1/(2\ell)]$ with smooth proper models. At each closed point equality at $2$ implies equality of Frobenius polynomials at $\ell$ by independence of the prime for smooth projective cohomology, with the same Tate twist. Apply Chebotarev density and Brauer--Nesbitt, then semisimplicity for abelian varieties. Thus semisimplicity of $V_\ell$ alone suffices for the unmarked rational conclusion there. This argument does not identify the Betti marking or eliminate extensions by traces.

\begin{proposition}[Maximal abelian part]\label{univ}
Let $K$ be finitely generated. For this proposition assume the dyadic Mumford--Tate equality for $H^1(P)\oplus V$ with the Tate line adjoined, for each $P/K$ \cite[Thm.~A at $2$]{Mixed}. At every prime $\ell$ the map
\[
 \Hom_K(A,P)\otimes\Q_\ell \longrightarrow
 \Hom_{G_K}(H^1_\ell(P),V_\ell),\qquad u\longmapsto a_\ell u^*
\]
is an isomorphism. It remains an isomorphism with $\Z_\ell$ coefficients and the torsion-free target lattice.
\end{proposition}
\begin{proof}
At $2$ every invariant map is fixed by the connected algebraic monodromy group. By the additional assumption it belongs to the scalar extension of the space of rational Hodge maps, since invariants commute with scalar extension. Each such map has image in $W$. The same containment holds at all primes by Lemma~\ref{transfer}, since having image in $W$ is a rational linear condition. Now use Theorem~\ref{main} and the Tate homomorphism theorem for abelian varieties over finitely generated fields of characteristic zero. For integral maps the image belongs to the saturated lattice. For saturation, reduce the map on homomorphisms modulo $\ell$. Every residue is represented by an actual homomorphism, and one killing $A[\ell]$ factors through $[\ell]_A$ over $K$.
\end{proof}

The finite generation condition in Proposition~\ref{univ} is essential for such a general assertion. Over $\C$ the Galois group is trivial. Even over $\Q$ an arbitrary chosen Hodge subspace need not descend. For example take $X=E\times E^{(d)}$ for an elliptic curve and a quadratic twist by a nonsquare $d$, with $r=0$. The graph in cohomology of the twisting identification over $\Q(\sqrt d)$ is carried to the graph of its negative. The maximal effective part is the whole direct sum and avoids this obstruction.

\section{Two integral qualifications over the rationals}
Mazur's discussion \cite[p.~38]{Maz} includes a display with $\Z_\ell$ coefficients and a uniqueness assertion within an isogeny class. The following examples concern the literal unpolarized display. They use neither (D) nor (E).

\begin{proposition}
There is a smooth projective threefold over $\Q$ with $h^{3,0}=0$ and nonzero free middle cohomology for which the full integral third cohomology at $2$ cannot be realized by an abelian variety.
\end{proposition}
\begin{proof}
In $\PP^5$ let $T$ be given by $\sum_{j=1}^6 j^a x_j^2=0$ for $a=0,1,2$. Every three coefficient columns are independent by Vandermonde. A point has at least four nonzero coordinates and the Jacobian has rank three there. The involution $\iota$ changing the last three signs acts freely since each fixed plane has at most three nonzero coordinates. This is the standard Enriques construction. The complete intersection $T$ is simply connected by Lefschetz, with trivial canonical bundle by adjunction. The involution acts by $-1$ on its residue two-form, since it preserves the equations and has determinant $-1$.

Thus $S=T/\langle\iota\rangle$ has $h^{2,0}=0$, and integral Poincar\'e duality gives
$H^3(S,\Z)\simeq H_1(S,\Z)=\Z/2$. Take $X=S\times E$ for any elliptic curve over $\Q$. Then $h^{3,0}(X)=0$, and the product of an ample class with $H^1(E)$ gives a nonzero rational summand. Projection onto $S$ has a section, so the $2$-torsion survives in $H^3(X,\Z)$ and, by comparison, in $H^3_{\et}(X_{\bar\Q},\Z_2(1))$. First cohomology of an abelian variety is torsion-free.
\end{proof}

\begin{proposition}
There is a smooth projective rational threefold $X/\Q$ with torsion-free $H^3$ and $h^{3,0}=0$ for which two nonisomorphic abelian varieties over $\Q$ realize $H^3_{\et}(X_{\bar\Q},\Z_\ell(1))$ at every prime, if the isomorphisms may be chosen separately.
\end{proposition}
\begin{proof}
We adapt the cyclotomic lattice construction of Bell \cite[\S3]{Bell} to the regular representation so that the first variety occurs on a threefold. Put $L=\Q(\zeta_{47})^+$, with $G=\Gal(L/\Q)$ cyclic of order $23$, and take $E:y^2=x^3-x$. Then $\End_L(E)=\Z$ since $L$ is real and the extra endomorphisms require $i$.

Choose a primitive element $t$ of $L$. Embed $E_L$ in $\PP^3_L$ by
\[
 z=tw,\qquad y^2w=(x-ty)^3-(x-ty)w^2 .
\]
The conjugate cubics are disjoint. Distinct planes meet on $z=w=0$, where the point of the cubic is $[t:1:0:0]$ in coordinates $[x:y:z:w]$. Blow up their descended union in $\PP^3_\Q$ to obtain $X$. The centre is $E_L$ viewed over $\Q$ by composition, since this holds after splitting $L$. The integral blow-up formula identifies $H^3(X)(1)$ with $H^1$ of the centre. In particular it is torsion-free of level one. In \'etale cohomology the exceptional-divisor map gives, equivariantly,
\[
 H^3_{\et}(X_{\bar\Q},\Z_\ell(1))
 \simeq H^1_{\et}((\Res_{L/\Q}E_L)_{\bar\Q},\Z_\ell).
\]

Let $\zeta=\zeta_{23}$, $O=\Z[\zeta]$, $\pi=1-\zeta$. There is a nonprincipal ideal $J\subset O$ supported above $2$. Indeed the quadratic subfield $\Q(\sqrt{-23})$ has integers $\Z[\omega]$, $\omega=(1+\sqrt{-23})/2$. The prime $\mathfrak p=(2,\omega)$ has norm $2$ and is nonprincipal since $a^2+ab+6b^2$ never equals $2$ for integers $a,b$. Its class has order three. Indeed $1+\omega$ has norm $8$ and is prime to $\mathfrak p$, so generates the cube of the other prime above $2$. Now $J=\mathfrak p O$ has norm ideal $\mathfrak p^{11}$ down to the quadratic field, hence cannot be principal.

Identify $M=\Z[G]$ with the pairs $(a,b)\in\Z\oplus O$ satisfying $a\bmod 23=b\bmod\pi$. The generator acts by $(1,\zeta)$. Indeed evaluation at $1,\zeta$ is injective on polynomials of degree below $23$, and one may adjust the first value by multiples of $23$ using $\Phi_{23}$. Set
\[
 N=\{(a,b)\in M:b\in J\}.
\]
At every prime other than $2$ the inclusion $N\subset M$ is a local equality. At $2$ the congruence disappears and $J\otimes\Z_2$ is free of rank one over the product of discrete valuation rings $O\otimes\Z_2$. Thus the two lattices are locally isomorphic everywhere. Globally the quotients by $G$-invariants are $O$ and $J$, respectively, by the second projection, which is surjective since any residue modulo $\pi$ lifts to an integer. Its kernel in either case is $23\Z\oplus0$, exactly the invariants. A $G$-isomorphism of these quotients would be $O$-linear, which is impossible.

For a $G$-lattice $D$ let $E_D$ denote the twist of $E^{\operatorname{rk}D}$ by its integral matrix action. This is ordinary finite Galois descent, with $T_\ell(E_D)=T_\ell(E)\otimes D$. The regular twist $E_M$ is $\Res_{L/\Q} E_L$. An isomorphism $E_M\simeq E_N$ over $\Q$ would give an invertible integral intertwining matrix over $L$ since $\End_L(E)=\Z$. Local lattice isomorphisms nevertheless identify the Tate modules at each prime, and dually the first cohomologies. This gives the claimed two realizations.
\end{proof}

For an explicit local check choose the sign of $\sqrt{-23}$ so that $\omega=1+\sum_{j\in Q}\zeta^j$ for $Q$ the nonzero squares modulo $23$. For $b(x)=1+\sum_{j\in Q}x^j$ one checks $b^2-b+6=6\Phi_{23}$ modulo $x^{23}-1$, proving the formula. In $\mathbf F_2[x]$,
\[
 h=\gcd(\Phi_{23},b)=x^{11}+x^{10}+x^6+x^5+x^4+x^2+1 .
\]
Consequently $N$ is the kernel of $M\to O/J=\mathbf F_2[x]/(h)$. Lift $h$ with the displayed coefficients. The inclusion $N\to M$ has index $2048$, and multiplication by $h$ gives $M\to N$ of index $329$, since its circulant determinant on $M$ has absolute value $673792$. These coprime indices certify the local isomorphisms. The accompanying \texttt{anc/phantom-checks.py} checks the determinants, gcd and quadratic identity by exact arithmetic.

These examples explain the roles of torsion removal and a common marking. The second example does not address isomorphisms required to preserve specified polarizations. In the primitive middle-degree case, when $W=V$ and the entire middle group is primitive, the signed cup product is a unimodular polarization on the free lattice by Poincar\'e duality and Hodge--Riemann. Its induced principal polarization on the intermediate Jacobian descends to $K$ under Theorem~\ref{main}. The pairing is Galois equivariant with its Tate twist, and a polarization homomorphism is detected on a single Tate module.

\section{Transport through fixed classes over \texorpdfstring{$\Q$}{Q}}\label{bridge}
We now prove the comparison results used above. The essential point is to retain the full arithmetic action on the components. We shall establish the following two statements, using only the lifting argument of Section~\ref{reduction} and the number-field comparison of \cite{OAI}.

\medskip\noindent
\textbf{(L) Lifting with finite orbit.} For a rational Hodge class $v$ in $H^{2c}(Z,\Q(c))$ on a smooth projective complex variety there are a number field $F\subset\C$, a smooth projective $Y/F$, a morphism $j:Z\to Y_\C$ and a rational Hodge class $w$ of codimension $c$ on $Y_\C$ such that $v=j^*w$ and $w_2$ is fixed by $G_F$. The map $j$ may be defined only over $\C$.

\medskip\noindent
\textbf{(C) Comparison of fixed classes.} For a smooth projective scheme $T/\Q$, possibly disconnected, and $c\ge0$, there is a rational subspace $D\subset H^{2c}(T(\C),\Q(c))$ such that for every prime $\ell$,
\[
 D\otimes\Q_\ell=H^{2c}_{\et}(T_{\bar\Q},\Q_\ell(c))^{G_\Q}
\]
under Betti comparison. Each $d\in D$ has de Rham realization over $\Q$ in the twisted de Rham space. No Hodge assertion about every invariant is part of (C).

\begin{theorem}[Simultaneous transport]\label{induction}
Every rational Hodge class on a smooth projective complex variety has rational Hodge conjugates under all $\sigma\in\Aut(\C)$, simultaneously matching de Rham and every $\ell$-adic transport. This gives simultaneous transport of the markings used in Theorem~\ref{main}.
\end{theorem}
\begin{proof}
Proposition~\ref{lift} below gives (L) by the return and filtration results of \cite{Mon}. We prove (C) immediately after this argument. Neither derivation uses this theorem. Start with $Y,F,w$ as in (L). View $Y$ as a $\Q$-scheme $T$ by composing structure maps. This differs from the Weil restriction used earlier. Since $F/\Q$ is finite separable, $T$ is smooth projective and
\[
 H^{2c}(T(\C),\Q(c))=
 \bigoplus_{\tau:F\hookrightarrow\C} H^{2c}(Y_\tau,\Q(c)).
\]
Write $\pi$ for projection onto the inclusion summand. After extension to $\Q_2$, the restriction $\pi|_D$ identifies $D\otimes\Q_2$ with the $G_F$-fixed vectors there. Indeed the arithmetic representation is induced from $G_F$. An invariant tuple is uniquely reconstructed by transporting the inclusion entry to all cosets. This uses no rationality of the transported entries.

Since $w$ is rational and $w_2$ is fixed, $w$ lies in $\pi(D)$ by faithful flatness applied to the rational cokernel. The kernel of $\pi|_D$ is also zero, by the same argument on the kernel. Let $d\in D$ be its unique lift. At every prime, the $\tau$-entry of $d$ must now be the transport of $w_\ell$ by any extension of $\tau$, by invariance of the same tuple. The underlying $\Q$-space of $H^{2c}_{\dR}(Y/F)(c)$ is $H^{2c}_{\dR}(T/\Q)(c)$ since $F/\Q$ is \'etale. Thus the de Rham entries of $d$ are the embeddings of a single $F$-vector. Its inclusion entry is $w_{\dR}$ after base change. In particular the assertion of rationality is made in the twisted de Rham space. This vector lies in $F^0$ by faithful scalar extension at the inclusion, and therefore at every embedding. Each rational entry of $d$ is consequently Hodge, by purity of weight zero and complex conjugation.

For general $v$, pull the entry for $\sigma|_F$ back by $\,{}^\sigma j$. Functoriality gives both comparisons. Injectivity of de Rham comparison gives independence of the presentation. For a disconnected source argue componentwise.

For $g=\dim B>0$, duality and K\"unneth identify the map $f$ of Section~3 with a class in
\[
 H^{2g-1}(B,\Q)\otimes H^{2r+1}(X,\Q)(g+r)
 \ \subseteq\ H^{2(g+r)}(B\times X,\Q(g+r)).
\]
Transport respects the summand by compatibility of the K\"unneth decompositions. Hence the preceding result gives (D) at every prime. In \eqref{sum} this makes $t_\ell$ equivariant immediately. The lattice argument completing Theorem~\ref{main} works without Lemma~\ref{transfer}.
\end{proof}

\noindent\textbf{The independent deduction of (E).} The fixed-space part of (C) also implies (E). For $Y/k$ in (E), write $\End(H^m(Y))$ by duality as a sum of K\"unneth blocks of $H^{2d}(Y_d\times_k Y,\Q(d))$, where $Y_d$ is the union of source components of dimension $d$. View each product over $\Q$ by composition. Project the common fixed subspace to the inclusion summand as above and intersect with the desired rational block. Both operations commute with scalar extension.

\subsection*{Proof of (C) from the assembled comparison theorem}
Let $Z=T\amalg\PP^c$ over $\Q$, $U=H^{2c}(Z(\C),\Q)$ and $P$ the matrix from Betti to algebraic de Rham coordinates over $\C$, in rational bases. We need two assertions for this single ordinary, untwisted group.
\begin{enumerate}\setlength{\itemsep}{0pt}
\item There is one ideal $J\subset\Q[X_{ij},Y_{ij}]$ such that the ideal over $\Q_\ell$ vanishing on all $(\rho_\ell(g),\rho_\ell(g)^{-1})$, $g\in G_\Q$, equals $J\Q_\ell[X_{ij},Y_{ij}]$ at every prime.
\item For $B\in\End_\Q U$ commuting with $\rho_2(G_\Q)$, $PBP^{-1}$ has rational entries.
\end{enumerate}
Both follow from \texttt{G.ComparisonTheorem.assembled} in \cite{OAI}. We give the specialization since the connected dyadic group alone would be insufficient.

\smallskip\noindent
\emph{Object and frames.}
Take $K=\bot$ (the embedded rationals), $k=\Q$, its usual embedding $s$ and the singleton cell on $Z$ in degree $2c$. The cell has one term of degree zero and zero differential. The natural isomorphism \texttt{cohSingleIso} evaluates its cochains on $Z$ itself. A singleton refers to the number of terms, with no requirement of connectedness, equidimensionality or geometric irreducibility. The scheme $Z$ is separated and of finite type. The field condition \texttt{LandsIn} holds, and \texttt{GK\_bot} identifies the acting group with all of $G_\Q$. Choose frames using \texttt{applicability.frames}. By \texttt{applicability.cell} their system is geometric. This is the premise of \texttt{conclusions} by the definition of \texttt{AllSys}. No choice of frames has yet involved a prime.

\smallskip\noindent
\emph{The three coordinates.}
The Betti realization is singular cohomology of the complex points. For the geometric base change to $\bar\Q$, the finite coefficient groups use derived sections of the constant sheaf on the small \'etale site. The tower takes the inverse limit on cohomology and then tensors over $\Z_\ell$ with $\Q_\ell$. The relation \texttt{BETZRel} requires every reduction of an integral Betti class to correspond under analytification and the singular--sheaf comparison. The isomorphisms and scalar extension in \texttt{ArtinKit.assembled} ensure uniqueness and exclude the fallback definitions. By \texttt{geomBETIso\_castB} and \texttt{ActualCell.action}, $\rho_\ell$ is the matrix of geometric pullback in precisely this lift of the rational Betti basis. In particular it includes the permutations of the conjugate components.

For de Rham cohomology smoothness gives \texttt{fromN\_bijective}. The complex $N$ uses derived sections of the relative de Rham complex with trivial log structures. Indeed \texttt{ofSFT} puts the units on both schemes, and for this strict map \texttt{relEquiv} identifies the relative differentials with K\"ahler differentials. The criterion \texttt{single\_period\_fromN\_eq\_iff} compares analytified forms and the constant inclusion in the holomorphic de Rham complex. This is classical de Rham comparison. In \texttt{ActualCell.comparison}, \texttt{Expresses} writes the periods of the de Rham basis as columns in the Betti basis. Its matrix is $P^{-1}$. These identifications use the assembled comparisons in \texttt{Proofs/GeometricPeriodFields.lean}. No comparison of formal and classical Hodge filtrations is needed.

\smallskip\noindent
\emph{Conclusions.}
Use \texttt{conclusions.native.monodromy} for (1), with $J$ the ideal \texttt{GLRelations} over $\Q$ of the full group. The two values of the Boolean index of \texttt{glEntries} give the entries of the matrix and its inverse. For (2) apply \texttt{literal.intertwiner} to this geometric system twice and the matrix $B$ at $2$. The \texttt{arch} field of \texttt{RealizationHom} gives $D_0P=PB$ with $D_0$ over the embedded rationals. Its \texttt{et} field also gives commutation at every prime. Only a separate Frobenius conclusion has a cofinite restriction.

\smallskip\noindent
\emph{Fixed vectors.}
Use the rational block
\[
 M=\Hom_\Q\big(H^{2c}(\PP^c,\Q),H^{2c}(T,\Q)\big)
       \subset\End_\Q U,
\]
extended by zero. The top power of the hyperplane class identifies the source with $\Q(-c)$ compatibly with all comparisons, so this block realizes the required twist, including for $c=0$. Define
\[
 D=\ker\!\left(M\longrightarrow
     \operatorname{Mat}_{\dim U}(\Q[X,Y]/J),\qquad B\longmapsto BX-XB\right).
\]
Flat scalar extension and (1) identify $D\otimes\Q_\ell$ with the entire fixed space in the block. The projectors are rational in de Rham cohomology as well, so (2) gives the asserted rational de Rham class for each $B\in D$. This proves (C).

There is also a check of (2) using only the native conclusion. Its field \texttt{torsor} says the model of $\{P\}$ over the ground field is a right torsor. Thus $P^{-1}\sigma(P)$ satisfies $J$ for $\sigma\in\Aut(\C/\Q)$, since $P$ and $\sigma(P)$ satisfy the same rational equations. A rational commutator vanishing at $2$ vanishes modulo $J$ by faithful flatness. Hence $B$ commutes with $P^{-1}\sigma(P)$, so $\sigma(PBP^{-1})=PBP^{-1}$. The fixed field is $\Q$. Both readings use the same assembled theorem.

\section{Lifting Hodge classes for Theorem~\ref{induction}}\label{reduction}
We deduce (L) from two results of \cite{Mon} on ordinary Hodge flags. The two-scale argument avoids a general orbit index estimate, measurements of non-Hodge filtrations and paired embeddings.

\subsection*{The two analytic inputs}
Use the sheet construction and return estimate of \cite[\S4, Lemma~4.2]{Mon} and the wire rules and Hodge case of \cite[\S5, Theorems~5.2 and 5.5]{Mon}. We denote their consequences here by (S) and (H). Hot and cold refer to the upper and lower states.

To check applicability, spread the given variety as a smooth projective family over a smooth irreducible affine base over $\bar\Q$. Take the torsion-free integral local system in degree $2c$ with twist $c$ and adjoin the unit. Smooth proper comparison gives the compatible dyadic lattice. The de Rham bundle has its Gauss--Manin connection and algebraic Hodge filtration, transverse by Griffiths transversality. These are generators of the compatible presentations of \cite[\S8.1]{Mon}. No compatibility of a realization of the individual Hodge vector is presumed. The complex point of the spread is generic over $\bar\Q$ by construction. At an isolated point below we take its closure over $\bar\Q$ first, so the same condition holds on the resulting base. The zero-dimensional base is explicitly allowed. Take the fixed spreading of Theorem~5.5, including a field containing $i$, before the arithmetic images. An extra level-four cover is fixed and finite \'etale. The local lifts of both sheets and of the joining path therefore lie on the same lifted component by \cite[\S4.2]{Mon}.

\smallskip\noindent
\textbf{(S)} Work on a smooth irreducible affine base over $\bar\Q$ with a point $x$ generic over $\bar\Q$ and a regular function transcendental at $x$. Use the graph to include the function among the affine coordinates. Choose a local simply connected marking. For scales $k\to\infty$, there are smooth geometrically connected auxiliary varieties over number fields with two analytic sheets mapping into the chart. On the fine sheet the error from $x$ is $o(e^{-Ck})$ for every fixed $C$, and the function is submersive. On the coarse sheet only convergence is required. A path on the component mapping inside the chart identifies the markings on these sheets on the same component. This works after any required fixed shrinking, finite field enlargement and finite \'etale lift.

Let $\Gamma_k$ be the resulting arithmetic image on a given dyadic lattice. Mark finite data with orbit of size $d$. For either sheet there is one algebraic point with packets of embeddings prescribing the original and translated marks. They extend the same fixed ground embedding, and for absolute logarithmic height $h$ on the fixed spread and least absolute packet mass $\delta$ one has
\[
 \frac{1+h+\log k}{\delta}\le d k^{\alpha_0}\quad\text{(fine)},\qquad
 1+h\le k^{o(1)},\quad\delta^{-1}\le d k^{o(1)}
 \quad\text{(coarse)}
\]
with fixed $\alpha_0<1$. All lifts are retained when adjoining data.

\smallskip\noindent
\textbf{(H)} Use pure weight-zero smooth projective cohomology with twist and the unit. On the fixed spread over $E$, use one field $E_n\supset E$ containing the point and measurement data at scale $n\to\infty$. Both packets extend the chosen embedding of $E$. Require uniform convergence to the marked lift and use absolute masses (packet counts divided by $[E_n:\Q]$), with
$(1+h+\log n)/\delta\le n^\alpha$ for some fixed $0<\alpha<1$. A prescribed bounded list of arithmetic tests of arrows between states on bands of $O(\log n)$ digits has the same limiting answers at selected embeddings in the two packets. Indeed, for a map $f$ between states $X,Y$, prescribe the sizes of $Y$ and $Y\vee f_!X$ in one call. Equality tests the arrow by strict increase of size. All quotient maps, subgroup instructions and anchors must transport. In the notation of \cite{Mon}, choose $\max(7/10,(1+\alpha)/2)<\beta_-<\beta_+<1$.

Here are the rules for using these answers. A band of $b$ digits uses the lattice modulo $2^b$ on two real copies. Positions are measured in units of $\log_2 n$. The leftmost $j$ digits give the subgroup of multiples of $2^{b-j}$, and the rightmost $j$ give the quotient modulo $2^j$. Under grading the states restrict to those bands. For ordinary Hodge flags negative bands are cold and nonnegative bands hot. A hot band of positive limiting width on one complex coordinate has positive size, a cold one size zero. The bounded ambiguity at an endpoint costs zero in the limit.

Arrows add, subtract, compose and pass to quotient and subgroup residues when the maps factor. Every map into hot is an arrow. These statements concern the limiting order of \cite[\S5.1]{Mon}, with limits taken along a nonprincipal ultrafilter on the chosen sequence of scales. In particular one may first pass to an infinite failure subsequence. There is no injective arrow from a positive-size hot state into cold, by restriction to the image. In the same grid one may reason locally with auxiliary weight-zero flags of fixed bounded indices. Every fixed integral map preserving both flags is an arrow. The auxiliary states are cold sufficiently far to the left and hot sufficiently far to the right, uniformly in the grids. At error $o(e^{-Cn})$ for every fixed $C$ the two Hodge flags may be replaced by their central values by analyticity and flag stability. No such replacement is made on the coarse sheet.

\begin{lemma}[Exact fixation]\label{fix}
If $e$ is an integral Hodge vector at $x$ in such a family, then $\Gamma_k$ fixes $e$ for all sufficiently large $k$ on the fixed spread specified below.
\end{lemma}
\begin{proof}
Use the lattice $U=\Z\oplus V_{\Z}^{\,0}$, where $V_{\Z}^{\,0}$ denotes the free weight-zero lattice of the family, and set $v=(1,e)$, $b=\operatorname{rk}U$. Take the fixed spread for (H) and an arithmetic level-four cover \emph{before} defining $\Gamma_k$. Include the unit in every comparison. Work on any putative infinite failure sequence, passing to subsequences and taking limiting measurements there.

\smallskip\noindent
\emph{Fine sheet.} This step follows Fu \cite[Proposition~4.4]{Fu} and the test in \cite[\S15.2]{ZP}. Choose $\epsilon>0$ with $\alpha_0+2b\epsilon<1$, and put $l=\lfloor\epsilon\log_2 k\rfloor$. Write $\nu$ for the minimum dyadic valuation of the entries of a vector. If $\nu(gv-v)\le l$ for some $g\in\Gamma_k$, repeated squaring gives an element with equality, since
\[
 (g^2-1)v=2(1+2C)(g-1)v\qquad(g=1+4C).
\]
Mark $v$ modulo $2^{2l}$. The orbit size is at most $2^{2bl}$, so (S) allows (H) with $n=k$ and $\alpha_0+2b\epsilon<\alpha<1$. On the digits $[-l,l)$ test the column from the unit given by the mark. It is an arrow at the first packet since $v$ is Hodge at $x$. The second packet thus admits the arrow for $gv$. It also admits the arrow for $v$ by stability at $x$ in that same grid. Subtract the columns. The difference $2^l z$ has a unit coordinate in $z$, so kills the left subgroup of the source and factors as an injection from its right quotient into the left subgroup of the target. The universal properties of both residues give an arrow on these halves. Their limiting widths are $\epsilon>0$, so this would inject hot into cold. Thus all differences vanish modulo $2^{l+1}$ eventually.

\smallskip\noindent
\emph{Coarse sheet.} We replace the general orbit-index estimate in \cite{Fu} by a test for the single marked column. This adapts the change of scale in \cite[proof of Lemma~6.2]{Mon}. If the action still moves $v$, let
\[
 t=\min_{g\in\Gamma_k}\nu(gv-v)>l,
 \qquad \nu(gv-v)=t
\]
for a chosen witness $g$. Bound both flag indices of $U$ in absolute value by $p$. Use locally two rank-one states of weight zero with both flag jumps at $-p$ and at $p$, respectively. Fix $D>0$ so large that bands of width at most one near $-D/2$ are cold and those near $D/2$ are hot for both auxiliary states. Set
\[
 n=\lfloor 2^{t/D}\rfloor,\quad
 s=\lfloor\tau\log_2 n\rfloor,\quad 0<\tau<\min(1/4,1/(4b)).
\]
Then $n$ grows at least as a fixed positive power of $k$, even if $t$ has no upper bound. The mark $v\bmod 2^{t+s}$ has at most $2^{bs}$ translates, since the first $t$ digits are fixed. Thus in (S) the coarse estimates give
\[
 (1+h+\log n)/\delta\le n^{b\tau+o(1)}.
\]
In particular (H) applies with $\alpha=1/2$. Neither a new arithmetic image nor a rate of convergence on the coarse sheet is needed.

Take a band of $t+s$ digits starting at $-\lfloor t/2\rfloor$, so its first and last $s$ digits are in the stated extreme ranges. Put $A=U/2^{t+s}U$, $I=\langle 2^sv\rangle\subset A$ and $q:A\to A/I$. Use both copies throughout. The subgroup $I$ is fixed pointwise. With $X$ the state on $A$, test whether the map
\[
 \Z/2^s\Z\longrightarrow A/I,\qquad a\longmapsto q(av)
\]
is an arrow from hot to the quotient state $q_!X$. The map is well defined and the mark and quotient transport together. Its prescribed source is the last $s$ digits of the ordinary unit, so it is hot. The auxiliary lines below are used only to prove implications in each selected grid.

At the original packet the column $v$ from the auxiliary line with jumps at $-p$ to $X$ preserves both flags, regardless of the Hodge type of $v$ there. Composing with $q$ kills multiples of $2^s$, so the map factors from the rightmost $s$-digit quotient of the line. That quotient is hot. Identifying the two hot sources by the identity, (H) gives the arrow for $gv$ at the second packet.

Since the first coordinate of $gv-v$ vanishes, some fixed integral row $u$ of the form $u(a,z)=z_j-e_j a$ kills $v$ and satisfies $\nu(u(gv))=t$, after passing to a subsequence. It maps $X$ to the auxiliary line with jumps at $p$ by an arrow, and kills $I$. Its composite with the transported arrow is multiplication by $2^t$ times an odd unit into $\Z/2^{t+s}\Z$. This identifies the hot source with the leftmost $s$-digit subgroup of the auxiliary line, which is cold. Since $s/\log_2 n\to\tau>0$, this is impossible. The row is a local deduction in the selected grid, never an arithmetic instruction.
\end{proof}

\par\penalty-200\begin{proposition}\label{lift}
Assertion \textup{(L)} holds.
\end{proposition}
\begin{proof}
At a number-field point the fine test alone works. Clear denominators and adjoin the unit as in Lemma~\ref{fix}. After fixed spread and arithmetic level four, any fixed element moving $v$ can be squared to give valuation $l$ for all large $k$. Take a finite Galois splitting field of the marking over the fixed field of definition. In the two packets take all extensions of the fixed embedding giving, respectively, the mark and its prescribed translate. Their cardinalities are equal by the orbit--stabilizer formula. Their absolute masses are at least $2^{-2bl}$ divided by the fixed field degree and the height is bounded. This proves finite dyadic orbit.

We recall the passage to arbitrary points following \cite[\S\S3--4]{ZY}. An isolated point of the locally marked Hodge locus must be algebraic. Otherwise restrict to a smooth affine open of its closure over $\bar\Q$, taking a transcendental coordinate. Lemma~\ref{fix} gives geometric invariance of the marked vector on each sufficiently late auxiliary component, by integral comparison and torsion-freeness. The theorem of the fixed part \cite[Cor.~4.1.2]{Del} makes the squared Hodge norm of the sum of its nonzero-type components constant along that component. This uses a flat polarization of the variation. The constant tends to zero on the fine sheets. On the boundary of a small closed marked ball about the isolated point that norm has positive minimum. The component's image must leave the ball since the chosen regular function has nonconstant constructible image. Follow a path to its first exit. The marking agrees up to this exit, giving a contradiction.

For positive-dimensional branches use the finite algebraic space of pairs consisting of a point and an integral Hodge class of bounded polarization norm \cite{CDK}. The germ at a marked pair is locally the germ of the marked locus. Work over a small simply connected chart, where the class is a fixed lattice vector and the projection is a local embedding on its marked germ. On a smooth patch away from other branches, choose algebraic coordinate functions of the base over $\bar\Q$ giving local parameters on that patch. Their differentials remain independent in the ambient base. Slicing at nearby algebraic values isolates the class on the corresponding smooth slices. Apply the isolated case on each slice, restricting further to the smooth open of the algebraic closure locus of the point if necessary. The local inverse function theorem gives a dense set of algebraic points on the patch and hence a Zariski dense set on the projected component. Solving the equations of its vanishing ideal degree by degree shows that the component descends to $\bar\Q$.

Spread the given complex variety so the original point is generic over $\bar\Q$. Clear denominators of the class. Its projected component must fill the base, so its local branch has full dimension by finiteness. Analytic continuation keeps the class Hodge. The orbit at the base point is finite by integrality and the fixed norm on the positive definite space of type $(0,0)$. The finite \'etale cover corresponding to its stabilizer descends to $\bar\Q$ by invariance of the geometric fundamental group. Compactify the pulled-back total space smoothly and projectively over $\bar\Q$. By global invariant cycles \cite[\S4.1]{Del}, restriction to the original fibre has image the monodromy invariants on this cover. This surjection to its image splits in polarizable rational Hodge structures, giving a Hodge lift. Restore denominators and use the number-field case on this lift. A finite dyadic orbit has a closed stabilizer of finite index, hence an open stabilizer. Enlarge the field of definition to its fixed field. For several components take a common finite extension and the disjoint union of the targets.
\end{proof}

\noindent This proves the lifting assertion used in Theorem~\ref{induction} and completes the proof of Theorem~\ref{main}. In particular we never apply a number-field comparison theorem to the original transcendental point. Only the lift over a number field enters (C).

\subsection*{A smaller arithmetic input}
For $U=H^{2c}((T\amalg\PP^c)(\C),\Q)$ as in Section~\ref{bridge}, consider the following two assertions.
\begin{enumerate}
\item[(R)] The commutant at $2$ of the full arithmetic action is defined over $\Q$ in Betti coordinates.
\item[(I)] A rational endomorphism $B$ commuting at $2$ commutes at all primes and has $PBP^{-1}$ rational in an algebraic de Rham basis over $\Q$.
\end{enumerate}
\begin{corollary}\label{smaller}
The conclusions of Theorems~\ref{main} and~\ref{induction} follow from (S), (H), (R) and (I).
\end{corollary}
\begin{proof}
Intersect (R) with the block from projective space to $T$ to obtain $D$. Its scalar extension gives the whole fixed space at $2$. Each rational element of $D$ is fixed at every prime and has rational de Rham coordinates by (I). These are exactly the properties used in the tuple proof of Theorem~\ref{induction}. No surjectivity onto the fixed spaces at odd primes is needed.
\end{proof}

As shown in Section~\ref{bridge}, \texttt{native.monodromy} at $2$ gives (R), and \texttt{literal.intertwiner} gives (I). This uses less than the full fixed-space statement (C).

In particular, (R) cannot be replaced in this proof by a dimension assertion. For example, the line spanned by $(1,\xi)$ with $\xi\in\Q_2\setminus\Q$ projects isomorphically onto the first coordinate over $\Q_2$, but $1$ has no rational lift to that line. Input (I) concerns rational matrices and cannot be applied to such a lift.

\section{Checking the geometric input in the pure case}\label{seed}
We record a simplification of the realization at a cusp used for (H). It concerns the construction in \cite[\S8]{Mon}. It does not establish the analytic estimates on states. For primitive projective cohomology it suffices to compute a pairing on the image of specialization. This avoids requiring injectivity on the whole central cohomology.

After separating components, by Lefschetz decomposition and hard Lefschetz it suffices, up to summands and twists, to treat primitive middle cohomology of a smooth projective $m$-fold $Y$, $m=2p>0$. Indeed a primitive class in degree $i$ at most the dimension restricts injectively to a smooth complete intersection of dimension $i$. Its restriction is primitive since pushing its product with the hyperplane class back gives zero, and that pushforward is injective by dual weak Lefschetz. These operations have the three realizations, using inverse isomorphisms on their images. Degree zero becomes constant after finite cover. Work after fixed shrinking and finite extension as needed.

Let $D$ be a smooth very ample divisor on $Y$. Put $Z=Y\times\PP^1$ and use a degeneration in the linear system of $(\mathcal O_Y(D)\boxtimes\mathcal O(1))^a$ for large even $a$, with central member
\[
 C=a(D\times\PP^1)+(a/2)(Y_++Y_-),\qquad Y_\pm=Y\times\{\pm1\}.
\]
Let $J=H^m(C,\Q)^-$ for the involution exchanging the two copies by $z\mapsto-z$. Use a smooth nearby member $C_u$ and, after a power change to unipotent monodromy, the specialization $s$ into its limit cohomology. Write $P^m(Y)$ for the primitive group.

\begin{proposition}\label{pair}
The image $sJ$ belongs to the orthogonal complement of the ambient cohomology, and
\[
 sJ/\operatorname{rad}(sJ)\simeq P^m(Y)
\]
as Hodge structures, with the radical taken for the restricted middle pairing. This identification is compatible with the dyadic realization and inertia on the quotient is trivial.
\end{proposition}
\begin{proof}
The involution acts trivially on the cohomology of $D\times\PP^1$. Excision and the compact-support exact sequence identify $J$ with $H_c^m(Y\setminus D)$ via the difference of the two copies. Its restriction to $Y_+$ gives a surjection $r:J\to P^m(Y)$. Indeed the image is the kernel of restriction to $D$, which equals the primitive group since Gysin from $H^m(D)$ to $H^{m+2}(Y)$ is injective by dual weak Lefschetz. The restrictions of $x\in J$ to the three parts are $0,rx,-rx$.

Specialization preserves cup products and evaluates a top class against the central cycle with multiplicities. To see the latter assertion, the top cohomology of the reduced central fibre is detected by evaluations on components, since their intersections have smaller dimension. Represent its dual generators by local orientation classes at general smooth points of the components. Transverse slices meet a nearby divisor in the corresponding number of points counted with multiplicity, by the local degree of a zero of the defining equation. Excision gives the stated evaluation, unchanged by reparametrizing the disk. Thus for $x,y\in J$,
\[
 \langle sx,sy\rangle_{C_u}=a\langle rx,ry\rangle_Y .
\]
Ambient classes restrict equally on $Y_\pm$, so pairing with them gives zero. The primitive form is nondegenerate. Consequently $\ker(s|_J)\subseteq\ker r$ and $\operatorname{rad}(sJ)=s(\ker r)$. This proves the formula, including the possibility of a nonzero radical.

Specialization to the unipotent limit is a morphism of mixed Hodge structures with invariant image by the nearby-cycle argument of \cite[\S8, specialization as a morphism of mixed Hodge structures]{Mon}. Restriction and the central involution are algebraic. All the maps spread locally, with flat central groups by the closed-cover resolution of the normal crossings support. For the arithmetic maps use proper base change and the map of the central stalk to nearby cycles at each finite level, then take the inverse limit and rationalize. No splitting into eigenspaces modulo $2$ is required. The same kernel and image computation commutes with dyadic extension by comparison. No symmetry of the general member has been assumed.
\end{proof}

The difference calculation isolates just the pairing needed for the primitive quotient. For the generation by translates of algebraic classes in a pencil, and for the arithmetic realization used in the comparison theorem, see \cite[\S8]{Mon}. Proposition~\ref{pair} alone does not establish that realization.

\section{A quantitative reduction for the two tests}\label{direct}
We record a separate sufficient condition for the measurement step. The argument of Section~\ref{reduction} already has that step from \cite[Theorem~5.5]{Mon}. Here we retain the local rules in (H), and suppose the ordinary systems, including the unit, are presented on arithmetic subquotients of the original systems as in \cite[\S\S5,8]{Mon}. We call these original systems the seeds. Inertia means monodromy around the degeneration parameter. All arithmetic data for a measurement are transported together. The argument concerns the two columns in Lemma~\ref{fix} only.

\begin{lemma}[Graph and inverse image]\label{graph}
Each test of Lemma~\ref{fix} is determined by sizes on a bounded list of inertia-stable subgroups of products of the original seed wires, including Tate wires.
\end{lemma}
\begin{proof}
For states $x,y$ on $A,B$ and a map $f:A\to B$ take the subgroup residue of their product on the graph of $f$. Identify the graph with $A$. Its object is below $x$ by projection and equals $x$ precisely when $(1,f)$ is an arrow, by the subgroup property. Equality of sizes suffices. In the coarse test use the last $s$ digits of an ordinary unit as source. Before taking the target quotient by $I$, use
\[
 K=\{(a,z):qz=f(a)\}.
\]
Subtract the size on $0\oplus I$ from that on $K$ to obtain the graph size. This is conservation of size on the chain $0\oplus I\subset K$, followed by transitivity. Using a lift of $f$ as a homomorphism could fail for a nonsplit quotient.

In general the size on a subgroup of $V/U$ is the size on its inverse image in $V$ less that on $U$. Take products of the chains, including digit cuts, before applying this identity. We may choose the saturated seed quotient lattices from the start, clearing a fixed denominator in $e$ before forming $(1,e)$. A rational realization map and its inverse require only a fixed field enlargement. Inertia preserves the chains and is trivial on the marked quotients, so preserves all these inverse images. Their arithmetic instructions transport with the mark. No choice of a lift of a marked vector to the seed is involved.
\end{proof}

\begin{proposition}[One rectangle for subgroup sizes]\label{rectangle}
Use a common band on the seed wires of bounded normalized width. Write A for \cite{Ad}. Suppose that in its limiting metric the swap square is exact with cold baseline as in A, \S H.3, equation (H5). Write $y$ for the full main state, $o$ for its cold origin and $Q$ for the quotient of the labels dual to one of the subgroups of Lemma~\ref{graph}. Put $L=\lim\log|Q|/\log n$ at measurement scale $n$, and use signal units with cap width one. Let $Z_u$ read this quotient at amplitude $u\ge2$, with complementary coordinates cold. Write $x(H)$ for the external reading at amplitude $H$, $E=(o,x(1))$, $a=d(x(0),x(1))$, and $U$ for the swap operator. Set
\[
 H=u^2,\qquad B_u=d\big(UE,(Z_u,x(H))\big)^2.
\]
Then the size $\sigma$ on the subgroup satisfies
\[
 0\le \sigma-\frac{u^2L+H^2a^2-B_u}{2u}
 \le \frac{1}{2u}\left(d(y,o)^2+
             \frac{(d(y,o)+u\sqrt L)^2}{u^2-1}\right).
\]
\end{proposition}
\begin{proof}
The Busemann formula of A, \S D.6, and the residue estimate of \cite[\S10, measuring the length of a residue]{Mon} give
\[
 0\le d(y,Z_u)^2-u^2L+2u\sigma\le d(y,o)^2.
\]
Indeed the function of the reading has value $-\sigma$ at $y$ and $-uL$ at $Z_u$. Its Lipschitz bound $\sqrt L$ gives the lower inequality by completing the square, and squared distance comparison along the ray gives the upper one. This is the quotient calculation of \cite[\S10]{Mon} in signal units.

By the exact square assumption, A, (H5) gives
\[
 0\le B_u-H^2a^2-d(y,Z_u)^2
       \le d(y,Z_u)^2/(H-1).
\]
Add the two inequalities and use $d(y,Z_u)\le d(y,o)+u\sqrt L$. This proves the bound, also for $L=0$.
\end{proof}

\begin{corollary}\label{directresult}
For the arithmetic tests of Lemma~\ref{fix} it suffices that the two packets admit common selections of embeddings and grids for which the hypotheses of Proposition~\ref{rectangle} hold and the limiting $L,a,B_u$ agree between packets for every subgroup of Lemma~\ref{graph} and every fixed integer $u\ge2$. The selections are to work simultaneously for this list, with bounded $d(y,o)$.
\end{corollary}
\begin{proof}
For each subgroup the middle approximant is common. The errors tend to zero as $u\to\infty$ after passage to the measurement limit. Thus the subgroup sizes agree. Lemma~\ref{graph} transfers the arrow tests, which is all that is needed in the two comparisons.
\end{proof}

This criterion separates the metric estimate from the arithmetic selection problem. Agreement for choices depending on $u$ would require a further argument. In particular the quotient template can require a section of a nonsplit finite group extension. Invariance of the quotient under inertia need not give an invariant section. We do not infer comparison of all the added distances from the displacement conclusion of A, Theorem H.1. The proof in Section~\ref{reduction} directly prescribes finitely many sizes at a time and requires no such inference.

\clearpage\section{Dependencies and prior work}\label{sources}
Mazur \cite[p.~38]{Maz} describes the threefold problem. We use the general question in \cite[Introduction]{ACMV}. Achter, Casalaina-Martin and Vial \cite{ACMV0,ACMV} construct phantoms for the deepest geometric coniveau piece and descend the algebraic intermediate Jacobian. That rational piece lies in $W$. Prior cases include uniruled threefolds \cite{ACMV0} and Deligne's level-one complete intersections as recalled in \cite[Thm.~6.1]{ACMV}. The Walker model of Achter, Casalaina-Martin and Vial \cite[Cor.~C]{Walker} already realizes the integral coniveau lattice modulo torsion at every prime, in Tate module conventions. Our target is the intersection of the maximal effective Hodge subspace with the ambient free lattice. For the possible failure of saturation see the discussion of Ottem--Suzuki in \cite[Introduction]{Walker}. Equality of the rational pieces and algebraicity of the marking remain separate issues. The construction from Hilbert schemes and the problem for abstract Galois representations are separate questions.

The countability argument is \cite[Lemma 3.6]{PVZ}. The proof of Lemma 3.5 there already uses restriction of scalars and induction to realize a simple motive under conjectural hypotheses. Our argument uses the full sum of conjugate maps on cohomology, without simplicity, and controls the image of the integral lattice. The arithmetic inequivalence in Section~6 is related to Zarhin's classification \cite{Zar} and uses Bell's method \cite{Bell}. Its application here places the regular lattice in the third cohomology of a rational threefold.

\medskip\noindent
\textbf{Weight-one representations.} The number-field statement \texttt{GaloisForm.sum} in \cite{GLn} treats semisimple representations satisfying its weight-one polynomial condition by sums of constituents over an algebraic closure of a local field. Theorem~\ref{main} starts with the cohomology of a given variety and identifies one saturated integral Betti lattice simultaneously in all realizations. We use no result of \cite{GLn}.

\medskip\noindent
\textbf{Related transport results.} Goel \cite[Thm.~1.2]{Goel} states (D). His dyadic conclusion alone does not imply odd-prime equivariance. Barez \cite[Thm.~A]{Barez} derives common full groups from his assertion (Aff), giving (E) by taking commutants. His Theorem C already gives simultaneous transport under his hypotheses, using the dyadic results of \cite{Mixed} for the Hodge and de Rham assertions. We make no priority claim for general simultaneous transport.

\medskip\noindent
\textbf{Lifting.} Zhang and Yang \cite[Cor.~4.1--4.2]{ZY} give the pullback in (L) under their hypotheses (A1)--(A2). The proof here uses their geometric reduction and Fu's fine-sheet test \cite{Fu}. In Lemma~\ref{fix} we use a second packet comparison in place of \cite[Theorem~6.1]{Mon}. It needs no small-height basis for an orbit span and no Hodge hypothesis on a moving kernel.

The proof of (C) follows the interpretation of the full arithmetic ideal in \cite[\S2]{Barez} and checks the de Rham comparison as well. In the directory \texttt{lean/OAI/NumberTheory/Transcendence/} of \cite{OAI}, the principal references are
\begingroup\small\raggedright
\begin{itemize}\setlength{\itemsep}{0pt}
\item \texttt{Proofs/PeriodComparison.lean}, \texttt{G.ComparisonTheorem.assembled}.
\item \texttt{MumfordTate/G/ComparisonTheorem.lean}, fields \texttt{applicability}, \texttt{conclusions}, \texttt{literal}.
\item \texttt{MumfordTate/Realization/Actual.lean}, \texttt{ActualSystems.cell}, \texttt{ActualCell.action} and \texttt{comparison}.
\item \texttt{MumfordTate/G/NativeDefs.lean} and \texttt{LiteralDefs.lean}, \texttt{NativeResults.monodromy} and \texttt{LiteralResults.intertwiner}.
\end{itemize}
\endgroup
We use the stated OpenAI results as theorems. In particular our citation includes an internal theorem of the Lean development beyond the advertised challenge statements. The printed connected dyadic orbit estimate alone would not suffice. This manuscript gives a mathematical argument, without a local kernel replay or a formalization of the descent. The replay report \cite{Replay} concerns the family 383 challenges and their imports. The separate metric criterion of Section~\ref{direct} is unnecessary for Theorems~\ref{main} and~\ref{induction}.

\end{document}